\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[margin=1in,headheight=14pt,headsep=13pt]{geometry}
\usepackage{xcolor,fancyhdr}
\definecolor{ink}{RGB}{24,61,82}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink]{hyperref}
\hypersetup{pdftitle={Twenty Steiner systems with block size eight and a family of group divisible designs},pdfauthor={Christopher Nelson}}
\newtheorem{theorem}{Theorem}
\newcommand{\F}{\mathbb F}
\newcommand{\Z}{\mathbb Z}
\newcommand{\AGL}{\operatorname{AGL}}
\newcommand{\Syst}{S(2,8,v)}
\newcommand{\sect}[1]{\section*{\color{ink}#1}}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink} Twenty Steiner systems with block size eight\\[3pt]
and a family of group divisible designs\par}
\vspace{8pt}
{\large Christopher Nelson}\\[2pt]
{\small Multitude Observatory - Multipass AI LLC\\
\href{https://orcid.org/0009-0008-1359-2574}{ORCID 0009-0008-1359-2574}}
\end{center}
\begin{abstract}
We construct Steiner systems $S(2,8,v)$ at twenty orders left undecided by Abel and Greig. Two lists of affine maps give an $8$-GDD of type $56^q$ for every prime power $q\ge19$ with $q\equiv3\pmod4$. We include all seeds and a verifier.
\end{abstract}

\sect{1\quad Results}
A Steiner system $\Syst$ is a set of $v$ points with blocks of eight distinct points such that every unordered pair lies in exactly one block. In an $8$-group divisible design ($8$-GDD) the points are partitioned into groups. A pair from different groups occurs once and a pair from one group never occurs. The type $g^u h^w$ specifies $u$ groups of size $g$ and $w$ of size $h$.

\begin{theorem}\label{main}
A Steiner system $\Syst$ exists at each of the following orders, grouped by residue modulo $56$.
\[
\begin{array}{rl}
56t+1 & 337,\ 785,\ 1065,\ 1177,\ 1233,\ 1345,\ 1401,\ 1457,\ 1513,\ 1737,\ 2241,\ 3305,\ 3473,\\
56t+8 & 736,\ 1128,\ 1240,\ 1296,\ 1408,\ 1464,\ 1520.
\end{array}
\]
\end{theorem}
\begin{theorem}\label{family}
For every prime power $q\ge19$ with $q\equiv3\pmod4$, there is an $8$-GDD of type $56^q$ obtained by right translation of a relative difference family on $\AGL(1,8)\times(\F_q,+)$.
\end{theorem}

\noindent
Abel and Greig \cite[Tables 3.8 and 3.9, p.~73]{hand} listed 38 possible exceptions. Theorem~\ref{main} treats thirteen entries of the first table and seven of the second. Nine other orders have been reported by Hetman \cite{het} ($225$), Costa, Feng and Wang \cite{cfw} ($624,1576$), Wang, Feng and Wang \cite{wfw,kh} ($3417,3753$), and Kova\v l and Hetman \cite{kh} ($1793,1961,2577,2913$). For $2241$ we use one of Hetman's designs at $225$ as a filling in Section~9.

A group of size $56$ is useful because $56+1$ and $56+8$ are the sizes of a projective and an affine plane with lines of eight. A single design on groups of this size can therefore supply two orders. For example, $25$ groups yield both $1401$ and $1408$. The same idea with unequal groups accounts for the orders $785,1177,1240,1457,3473$. Groups of size $49$ and $112$, filled on eight common points, give $1233$ and $1345$ in Section~7 and $1128$ in Section~8.

Theorem~\ref{family} gives a uniform construction even for some known parameters. Among eligible $q<100$, Table 3.20 of \cite[p.~75]{hand} includes $43,71,79,83$ and omits $19,23,27,31,47,59,67$. Our contribution is an explicit pair of lists, together with field coordinates that bring the range down to $19$. Our literature search may have missed recent or unindexed results. We make no priority claim, no assertion about resolvability and no nonexistence claim.

\newpage
\sect{2\quad A construction on the affine group}
Write $H$ for a finite group. A row is a list of points $(u_i,x_i)$ of $H\times\F_q$. We use the ordered differences
\[
             (u_i u_j^{-1},\,x_i-x_j),\qquad i\ne j .
\]
Suppose these differences, over all rows, give $H\times\F_q^*$ exactly once. Take every common right translate of every row, replacing $(u,x)$ by $(uh,x+c)$ for $h\in H$ and $c\in\F_q$. For two target points with distinct field coordinates, the difference picks a unique ordered pair of columns. There is exactly one translation sending the second column to the second target, and equality of differences then sends the first to the first. No two columns can have the same field coordinate. Thus rows of length eight give an $8$-GDD of type $|H|^q$, grouped by field coordinate. This is the relative difference family criterion used below. It also accounts for pairs in rows of mixed lengths in Section~5.

\begin{proof}[Proof of Theorem~\ref{family}]
Use $H=\AGL(1,8)$. Write $\F_8=\F_2[X]/(X^3+X+1)$ and encode polynomials by their binary digits with constant term first (least significant). Label $z\mapsto X^b z+a$ by $8b+a$, with $0\le b<7$. Products are compositions with the right map applied first. Thus the quotient of labels $8b+a$ and $8d+c$ represents the map
\[
                     z\longmapsto X^{b-d}z+a-X^{b-d}c .
\]
Here $X$ has order seven. Repetition of a group label within a row is allowed.

Take two rows of eight with distinct field coordinates within each. For each ordered pair of columns in a row retain $u_i u_j^{-1}$ precisely when $x_i-x_j$ is a nonzero square. We require the resulting 56 labels to be $0,\ldots,55$ once each. Indeed, $-1$ is a nonsquare, so reversal gives all 56 inverse labels for the nonsquares. Multiply the field coordinates in each row by every nonzero square. For each quotient this takes its square difference once through all squares and its nonsquare difference once through all nonsquares. The resulting $q-1$ rows satisfy the criterion.

For $q\ge128$, orient $x\to y$ when $x-y$ is a nonzero square. Every tournament on at least $2^{k-1}$ vertices contains an ordered $k$-tuple with all edges forward. For $k=1$ this is immediate. Otherwise a vertex has at least $2^{k-2}$ neighbours on one side. Apply induction there and prepend or append the vertex as appropriate. Use the resulting forward eight as the field tuple in both rows, with group labels
\[
 (0,28,42,54,50,44,30,0),\qquad (8,16,39,0,1,32,21,11).
\]
The quotient formula gives all labels once for $i<j$ in these two lists. For example the first two columns of the first list give $X^{-3}z+X^{-3}X^2$, of label $37$. As a check, the first list contributes
\[
\begin{gathered}
0,2,4,6,9,12,13,15,17,19,22,23,27,28,\\
30,31,34,35,37,38,41,42,44,45,49,50,51,54
\end{gathered}
\]
in sorted order, and the second contributes the complement. This test is independent of $q$.

For $19\le q<128$ the eligible fields are precisely those on the next page. The two lists just used can be permuted independently here, as different field tuples may induce different orientations. Use the two group lists in the first line of the table and the field coordinates opposite $q$. Direct application of the square test gives all 56 labels for each line, completing the proof. The verification program checks both tests.
\end{proof}

\newpage
\sect{3\quad Small fields and fillings}
All extension field labels use base-$p$ digits in increasing degree, starting at the units digit in characteristic $p$. In the table only $27$ is a proper prime power. For it use $T^3=T+1$ over $\F_3$. The cubic has no root in $\F_3$. Each half of a line supplies eight coordinates in column order. The first line gives the group labels for every subsequent line.

\begin{center}
\small
\begin{tabular}{rll}
\toprule
 & First row & Second row\\
\midrule
$H$ & $0,0,28,30,42,44,50,54$ & $0,1,8,11,16,21,32,39$\\
\midrule
19 & $0,1,18,8,10,9,11,2$ & $0,18,7,10,1,14,11,12$\\
23 & $0,1,18,16,19,17,10,7$ & $0,11,12,16,9,8,1,7$\\
27 & $0,1,23,10,20,15,26,17$ & $0,7,14,17,15,23,12,24$\\
31 & $0,1,14,18,16,7,26,25$ & $0,20,19,23,15,11,12,25$\\
43 & $0,1,26,40,12,22,42,5$ & $0,8,2,21,18,40,11,26$\\
47 & $0,1,34,29,6,13,32,5$ & $0,37,24,40,17,11,27,14$\\
59 & $0,1,41,9,37,19,57,13$ & $0,54,25,31,10,20,45,57$\\
67 & $0,1,21,49,5,54,30,9$ & $0,21,66,38,9,60,43,59$\\
71 & $0,1,33,48,45,13,15,43$ & $0,43,30,37,3,27,47,9$\\
79 & $0,1,62,40,43,24,77,76$ & $0,3,11,5,26,68,69,2$\\
83 & $0,1,25,76,24,9,66,52$ & $0,10,63,58,59,6,31,81$\\
103 & $0,1,37,39,67,49,53,7$ & $0,90,5,77,7,94,101,51$\\
107 & $0,1,61,56,16,44,50,80$ & $0,99,74,67,72,49,22,54$\\
127 & $0,1,30,27,113,10,45,116$ & $0,109,89,2,102,120,22,44$\\
\bottomrule
\end{tabular}
\end{center}

\noindent\textbf{Filling groups.}
Adjoin one point to all groups in common and put a Steiner system on each enlarged group. Alternatively adjoin eight common points forming a block of each filling and retain that block just once. Pairs within an original group and pairs from it to a new point occur in its filling alone. Pairs among the new points occur in the common block when there are eight. All other pairs were covered by the GDD.

For groups of size $56$ use the lines of $\mathrm{PG}(2,7)$ on 57 points or $\mathrm{AG}(2,8)$ on 64 points. The first plane is the affine plane over $\F_7$ completed by a point for each direction and one line of these points. In the second, take the common line $x=7$ in the binary encoding. Thus Theorem~\ref{family} gives both $56q+1$ and $56q+8$. We use it at $q=23,27,59$ for $1296,1513,1520,3305$. It also gives $1065,1737$, for which we supply alternative seeds on the next page.

\noindent\textbf{Larger fillings.}
For $s=16,32$ take the affine points satisfying
\[
  a x^2+xy+y^2\in\langle1,X,X^2\rangle_{\F_2},\qquad
  (s,a)=(16,X^3)\ \text{or}\ (32,1)
\]
over $\F_s$ with moduli $X^4+X+1$ and $X^5+X^2+1$, respectively. These are Denniston type arcs (see \cite[Sec.~2.1]{maes}). Direct enumeration gives $120$ and $232$ points, respectively. Intersect with $y=mx+b$ and $x=b$ for all field parameters. There are $255$ and $957$ nonempty intersections, respectively, each of size eight. Every pair selects its unique affine line, proving the filling property without relying on an arc theorem.

\newpage
\sect{4\quad Three rows for each of three uniform designs}
Use $H=A\times\Z_7$, with $n=|A|$ and $\Z_m$ denoting integers modulo $m$. A seed entry $q(nb+a)+c$ represents $(a,b,c)\in A\times\Z_7\times\F_q$. Apply powers $0$ to $L-1$ of the map
\[
                (a,b,c)\longmapsto(\alpha(a),2b,gc).
\]
We specify all powers to take, so the construction requires no assumption about orbit lengths. For the quaternion group $Q_8$ label $i^u j^h$ by $u+4h$ with $0\le u<4$, $0\le h<2$, $i^4=1$, $j^2=i^2$, $ji=i^{-1}j$.

\begin{center}
\small
\begin{tabular}{rrrrl}
\toprule
$q$ & $n$ & $g$ & $L$ & Seed entries\\
\midrule
13 & 8 & 4 & 3 & $2,227,261,478,11,254,285,484$\\
 & & & 3 & $1,120,265,579,12,153,281,591$\\
 & & & 6 & $104,476,339,526,241,3,440,199$\\
\midrule
25 & 8 & 6 & 6 & $1,255,972,1306,4,270,983,1349$\\
 & & & 6 & $1,409,545,735,54,471,555,765$\\
 & & & 12 & $600,791,1013,49,246,453,833,112$\\
\midrule
13 & 16 & 2 & 6 & $58,1368,541,1068,59,1414,577,1129$\\
 & & & 6 & $121,25,424,1163,139,40,447,1177$\\
 & & & 12 & $624,802,1097,1159,58,495,907,1351$\\
\bottomrule
\end{tabular}
\end{center}

For $(q,n)=(13,8)$ take $A=Q_8$ and $\alpha(i^u j^h)=i^{h-u}j^h$.
For $(25,8)$ use the additive group of $\F_8$ and $\alpha(a)=a\mathbin{\mathrm{xor}}\lfloor a/2\rfloor$ on the labels. In $\F_{25}$ take $T^2=2$ over $\F_5$, so $6$ denotes $1+T$. For $(13,16)$ take $A=Q_8\times\Z_2$, encoding a quaternion of label $w$ and a bit $z$ by $2w+z$. The images under $\alpha$ in order from label zero are
\[
         0,5,3,6,4,1,7,2,10,15,13,8,14,11,9,12.
\]
Enumerating the ordered differences as in Section~2 gives respectively $672,1344,1344$ distinct differences with nonzero field coordinate, exactly $7n(q-1)$ in each case. Translate on the right. Fill the groups of size $56$ as in Section~3 to obtain $736$ and $1401,1408$. For groups of size $112$ use the 120-point filling with a common block to obtain $1464$.

\noindent\textbf{Alternative rows for $1065$ and $1737$.}
For $A=(\F_8,+)$ take $(q-1)/2$ powers starting at zero of $(a,b,c)\mapsto(a^2,3b,gc)$, squaring in the field $\F_8$ of Section~2. Each line below gives the labels $8b+a$ and the corresponding field coordinates $c$. The $q-1$ rows give exactly $56(q-1)$ distinct required differences. Fill with one shared point.

\begin{center}
\small
\begin{tabular}{rrll}
\toprule
$q$ & $g$ & $8b+a$ & $c$\\
\midrule
19 & 2 & $0,0,54,23,9,52,55,39$ & $0,1,8,14,12,9,15,6$\\
 & & $0,13,3,52,32,34,6,40$ & $0,2,16,5,10,1,18,6$\\
31 & 3 & $0,0,32,4,3,33,45,53$ & $0,1,23,20,3,14,18,7$\\
 & & $0,28,44,18,24,53,10,39$ & $0,1,3,4,24,8,12,28$\\
\bottomrule
\end{tabular}
\end{center}

\newpage
\sect{5\quad Mixing rows of length seven and eight}
Take rows on $\Z_7\times\F_q$ whose ordered differences cover $\Z_7\times\F_q^*$ exactly once. Require that the first coordinates of every seven-entry row run through $\Z_7$. Translate by every $(j,z)$. For a seven-entry row $R$, append the new point $p_{R,j}$ to its translate by $(j,z)$, using the same point for every $z$. For fixed $R,j$ each finite point occurs once with $p_{R,j}$, since its first coordinate determines the column and its second then determines $z$.

If there are $m$ seven-entry rows, this gives an $8$-GDD of type $7^q(7m)^1$. The small groups are the fibres of the field coordinate. The large group consists of the $7m$ new points, no two of which have met. Now add one point $\infty$ common to all groups. Complete each fibre to a block with $\infty$ and place a Steiner system on the large group with $\infty$.

\begin{center}
\small
\begin{tabular}{rrrrrrl}
\toprule
$v$ & $q$ & $m$ & Eight-entry rows & $7(q-1)$ & $7m+1$ & Filling\\
\midrule
785 & 103 & 9 & 6 & 714 & 64 & Affine plane\\
1177 & 151 & 17 & 6 & 1050 & 120 & Arc\\
1240 & 169 & 8 & 15 & 1176 & 57 & Projective plane\\
1457 & 199 & 9 & 18 & 1386 & 64 & Affine plane\\
3473 & 463 & 33 & 33 & 3234 & 232 & Arc\\
\bottomrule
\end{tabular}
\end{center}

The cases $q=103$ and $q=151$ are given in Section~6. For $q=169$ use $T^2=2$ over $\F_{13}$ and $g=4+T$ (label 17) of order seven. Include each of the following rows once, writing $[158]$ for the element with label 158.
\[
 \{(k,g^k):0\le k<7\},\qquad
 \{(0,0)\}\cup\{(1,[158]g^k):0\le k<7\}.
\]
Thus at $1240$ the type before filling is $7^{169}56^1$. For the remaining rows at $q=169,199,463$ use the following seeds. Take $L$ powers starting at zero of $(x,y)\mapsto(dx,gy)$ in each line. All entries are field or residue labels.

\begin{center}
\small
\begin{tabular}{rrrrll}
\toprule
$q$ & $d$ & $g$ & $L$ & $x$ & $y$\\
\midrule
169 & 1 & 17 & 7 & $0,1,2,3,4,5,6$ & $0,2,22,85,114,98,126$\\
 & & & 7 & $0,0,0,0,1,4,5,5$ & $0,139,136,124,24,46,161,155$\\
 & & & 7 & $0,0,1,1,2,3,4,5$ & $0,16,71,96,101,119,14,54$\\
\midrule
199 & 2 & 175 & 9 & $0,1,2,3,4,5,6$ & $0,1,127,186,9,158,55$\\
 & & & 9 & $0,0,0,0,0,1,2,3$ & $0,139,78,82,198,14,18,155$\\
 & & & 9 & $0,0,1,2,3,4,5,6$ & $0,9,180,68,196,27,195,192$\\
\midrule
463 & 2 & 179 & 33 & $0,1,2,3,4,5,6$ & $0,274,152,298,399,215,173$\\
 & & & 33 & $0,0,0,0,1,1,2,3$ & $0,261,367,83,99,181,392,438$\\
\bottomrule
\end{tabular}
\end{center}

If there are $b$ eight-entry rows, the difference count forces $42m+56b=7(q-1)$, or $6m+8b=q-1$. This gives the row counts above. Enumeration verifies that all the differences are distinct and have nonzero second coordinate.

\noindent\textbf{The cyclic case.}
Finally, in $\Z_{337}$ use the two seeds
\[
 (0,1,10,53,190,237,257,298),\qquad(0,4,27,35,170,199,277,295).
\]
Multiply each by $1,128,128^2$ modulo $337$. The six rows give the 336 nonzero ordered differences once each. Taking every translate gives $2022$ blocks.

\newpage
\sect{6\quad Fixed rows for 785 and 1177 points}
Use $q=103$ in Section~5. The map $T(x,y)=(2x,46y)$ has order three since $2^3=1$ modulo seven and $46^2=56$, $46^3=1$ modulo 103. Take the nine pairs
\[
\begin{gathered}
 (7,82),\ (35,97),\ (90,74),\ (34,37),\ (10,28),\\
 (15,83),\ (41,56),\ (12,8),\ (50,36).
\end{gathered}
\]
Each pair $(a,b)$ supplies a single row with first coordinates in order from zero through six and second coordinates
\[
                 (0,a,46a,b,56a,56b,46b).
\]
Multiplication by two cycles $(1,2,4)$ and $(3,6,5)$, so $T$ fixes each row as a set. Take each of the following two rows together with its images under $T$ and $T^2$.
\[
\begin{gathered}
 (0,0), (0,1), (0,22), (0,84), (0,89), (1,48), (2,36), (3,41),\\
 (0,0), (0,23), (0,91), (0,101), (1,66), (1,99), (2,52), (3,21).
\end{gathered}
\]

\noindent\textbf{A shorter difference test.}
For pairs in the two displayed seeds with equal first coordinates, take the difference of the second coordinates modulo the action of $\langle -1,46\rangle$ by multiplication. The $10+7=17$ differences represent all 17 cosets in $\F_{103}^*$ once each. Indeed one can check this by replacing each difference $d$ by the least positive residue among $\pm d,\pm46d,\pm56d$ and counting distinct values. The images of the seeds and reversal therefore supply all 102 differences with first coordinate zero.

For each remaining unordered pair in the seeds choose the direction with first difference $2^i$, $0\le i<3$. This is unique since $1,2,4$ and their negatives partition the nonzero residues modulo seven. Multiply its second difference by $46^{-i}$, bringing the first difference to one under $T^{-i}$. This gives $18+21=39$ values. In each fixed row take simply the seven differences $y_x-y_{x-1}$ with indices modulo seven. The resulting $39+9\cdot7$ entries together sort to $1,\ldots,102$. This is the small partition problem used to find the rows. Each fixed row contributes seven entries summing to zero by telescoping, so the 39 values must also sum to zero in the field.

Reversal and $T$ now give every difference with nonzero first coordinate. The program checks all $9\cdot42+6\cdot56=714$ differences directly. Translation gives $15\cdot721=10\,815$ blocks of an $8$-GDD of type $7^{103}63^1$. Add the common point, the 103 fibre blocks and the 72 lines of $\mathrm{AG}(2,8)$. This gives $10\,990$ blocks.

\noindent\textbf{The order 1177.}
Use $q=151$ in the same way. The map $T(x,y)=(2x,32y)$ has order three since $32^2=118$ and $32^3=1$ modulo 151. Take the seventeen pairs
\[
\begin{gathered}
 (80,52),\ (22,117),\ (37,140),\ (65,111),\ (14,29),\ (77,71),\\
 (111,147),\ (69,137),\ (4,16),\ (60,118),\ (51,83),\ (12,109),\\
 (44,142),\ (32,21),\ (8,133),\ (82,148),\ (24,48).
\end{gathered}
\]
Each pair $(a,b)$ supplies the row with first coordinates zero through six and second coordinates $(0,a,32a,b,118a,118b,32b)$, fixed by $T$ as a set. Take each of the following two rows together with its images under $T$ and $T^2$.
\[
\begin{gathered}
 (0,0), (0,1), (0,9), (0,48), (0,67), (0,101), (1,142), (2,121),\\
 (0,0), (0,18), (0,42), (0,78), (0,99), (1,29), (2,134), (3,110).
\end{gathered}
\]
The program checks directly that the $17\cdot42+6\cdot56=1050$ ordered differences of these $23$ rows are the elements of $\Z_7\times\F_{151}^*$, once each. Translation gives $23\cdot1057=24\,311$ blocks of an $8$-GDD of type $7^{151}119^1$. Add the common point, the 151 fibre blocks and the 255 blocks of the 120-point arc design of Section~3. This gives $24\,717$ blocks.

\noindent\textbf{Labels in the archive.}
In Section~5 and here, use $7y+x$ for a finite point, $7q$ for $\infty$, and $7q+1+7t+j$ for $p_{R,j}$ when $R$ is short row number $t$ starting at zero, in order of generation. At $785$ the affine point $(u,w)$ has label $721+8u+w$. At $1177$ the points of the arc, in lexicographic order of the pairs $(x,y)$ of binary labels, receive the labels $1057,\ldots,1176$.

\sect{7\quad Twenty-five groups of 49}
Let $G=\Z_7^2\times\F_{25}$ with $\F_{25}=\F_5[u]/(u^2-2)$, and write a point as $(x_0x_1,y_0y_1)$ for $((x_0,x_1),y_0+y_1u)$. The element $w=3+2u$ satisfies $w^2=2+2u$ and $w^3=-1$, so it has order six. Let
\[
   \Psi\bigl((x_0,x_1),y\bigr)=\bigl((2x_0,2x_1),wy\bigr),
\]
an automorphism of $G$ of order six with $\Psi^3(x,y)=(x,-y)$. Differences are $(x-x',y-y')$ and the criterion of Section~2 applies with the group $\Z_7^2$ written additively. A \emph{half seed} lists four points $(x,y)$ and stands for the eight points $(x,\pm y)$. It is fixed by $\Psi^3$ and we take its images under $\Psi^0,\Psi^1,\Psi^2$. Of every other seed we take the stated number $L$ of images, starting with $\Psi^0$.

\begin{center}
\small
\begin{tabular}{rll}
\toprule
$v$ & $L$ & Seed\\
\midrule
1233 & half & $(00,10),\ (45,42),\ (36,11),\ (22,24)$\\
 & 6 & $(00,00),(33,32),(24,02),(20,12),(22,33),(40,11),(03,41),(56,40)$\\
 & 6 & $(00,00),(11,10),(01,20),(23,24),(26,02),(36,23),(63,03),(64,32)$\\
 & 6 & $(00,00),(14,23),(04,30),(06,22),(41,14),(46,02),(51,32),(54,20)$\\
\midrule
1345 & half & $(00,10),\ (44,12),\ (26,11),\ (14,34)$\\
 & 6 & $(00,00),(10,21),(05,41),(21,44),(24,13),(26,43),(55,02),(66,03)$\\
 & 6 & $(00,00),(01,02),(22,44),(63,20),(24,34),(65,04),(06,10)$\\
 & 6 & $(00,00),(12,22),(22,14),(30,11),(43,02),(53,01),(62,12)$\\
 & 2 & $(00,00),(42,21),(21,31),(14,03),(44,32),(22,40),(11,33)$\\
 & 2 & $(00,00),(01,23),(04,10),(02,22),(61,30),(34,11),(52,14)$\\
\bottomrule
\end{tabular}
\end{center}

\noindent\textbf{The order 1233.}
The $3+18=21$ rows of eight have $21\cdot56=1176$ ordered differences, and enumeration shows that these are the elements of $\Z_7^2\times\F_{25}^*$ once each. The $21\cdot1225=25\,725$ translates form an $8$-GDD of type $49^{25}$ whose groups are the fibres of the field coordinate. Adjoin eight common points. On each group with the common points place $\mathrm{PG}(2,7)$ as in Section~3, the group being the affine plane on its coordinates $(x_0,x_1)$ and the common points the line of directions. Keeping that line once gives $25\,725+25\cdot56+1=27\,126$ blocks.

\noindent\textbf{The order 1345.}
The first two seeds give $3+6=9$ rows of eight. The last four give $6+6+2+2=16$ rows of seven. The two rows with $L=2$ are fixed by $\Psi^2$ as sets. Attach to these four seeds, in order, the subgroups $\Lambda$ of $\Z_7^2$ generated by $(1,0)$, $(0,1)$, $(1,2)$ and $(1,2)$. Multiplication by two preserves each $\Lambda$, and enumeration shows that the seven first coordinates of each of the sixteen rows lie in the seven distinct cosets of its $\Lambda$. The $9\cdot56+16\cdot42=1176$ ordered differences are again the elements of $\Z_7^2\times\F_{25}^*$ once each.

Translate every row by all of $G$. For a row $R$ of seven with subgroup $\Lambda$ and a coset $K$ of $\Lambda$, append one new point $p_{R,K}$ to the $7\cdot25$ translates of $R$ by $(a,s)$ with $a\in K$. For fixed $R$ and $K$ a finite point $(x,y)$ occurs in exactly one of these translates: the entry of $R$ that is moved to it must have its first coordinate in the coset $x-K$, which determines the entry, and then $a$ and $s$. No block has two new points. With the $16\cdot7=112$ new points as one more group this is an $8$-GDD of type $49^{25}112^1$ with $25\cdot1225=30\,625$ blocks. Adjoin eight common points, fill each group of $49$ as for $1233$, and fill the group of $112$ with the 120-point arc design of Section~3, its block on the line $y=0$ being the common points. There are $30\,625+1400+255=32\,280$ blocks.

\noindent\textbf{Labels in the archive.}
The point $(x_0x_1,y_0y_1)$ has label $49(5y_0+y_1)+7x_0+x_1$. The common points are the last eight labels. The lines $x_1=mx_0+b$ of a group pass through common point number $m$ and the lines $x_0=b$ through number seven. Number the rows of seven from $r=0$ by seed, then by exponent. Write a coset as $c(1,0)+\Lambda$ for the second seed of seven and as $c(0,1)+\Lambda$ for the other three. Then $p_{R,K}$ has label $1225+7r+c$. The arc points, in lexicographic order of $(x,y)$ with the eight points on $y=0$ moved to the end, receive the labels $1225,\ldots,1344$.

\sect{8\quad Ten groups of 112}
Let $H$ be the set of triples $(b,e,z)$ with $b\in\Z_7$, $e\in\{0,1\}$ and $0\le z<8$, with the product
\[
   (b,e,z)(c,f,u)=\bigl(b+(-1)^e c,\ e\oplus f,\ z\oplus u\oplus ef\bigr),
\]
where $\oplus$ is the bitwise exclusive or and $ef$ is $1$ exactly when $e=f=1$. This is a group of order $112$ with identity $(0,0,0)$ and inverse $((-1)^{e+1}b,e,z\oplus e)$. Associativity holds because the sign acts through $e\oplus f$ and the term $ef$ is bilinear. It is not commutative. Number $(b,e,z)$ by $b+7e+14z$. The map
\[
   \alpha(b,e,z)=\bigl(b,\ e,\ z\oplus\lfloor z/2\rfloor\oplus4e\bigr)
\]
is an automorphism of order four.

Let $\F_9=\F_3[X]/(X^2+1)$ and $w=1+X$, of order eight. Number $w^i$ by $i$ for $0\le i<8$ and zero by $8$. On $H\times\F_9$ let $T(h,y)=(\alpha(h),w^2y)$. Each of the next four rows lists seven points as pairs of numbers $(h,y)$. Take each with its images under $T,T^2,T^3$.
\[
\begin{gathered}
(0,8),(50,1),(23,3),(101,6),(74,7),(61,4),(6,0),\\
(0,8),(22,1),(37,5),(52,0),(46,6),(19,3),(104,4),\\
(0,8),(1,1),(93,5),(87,3),(18,4),(96,7),(90,6),\\
(0,8),(85,0),(107,3),(52,4),(60,7),(54,1),(76,5).
\end{gathered}
\]
Each of the next two rows lists the numbers of eight elements of $H$, paired in order with the field elements numbered $0$ through $7$. Take each with its image under $T$ only.
\[
 (0,31,81,98,0,31,95,84),\qquad(0,54,94,10,14,12,66,52).
\]
The resulting sixteen rows of seven and four rows of eight have $16\cdot42+4\cdot56=896$ ordered differences $(hk^{-1},y-y')$ as in Section~2. Enumeration shows that these are the elements of $H\times\F_9^*$ once each.

Take every right translate $(hs,y+\delta)$ of every row, with $s=(c,f,u)\in H$ and $\delta\in\F_9$. To each translate of the row of seven with number $r$, counted from zero in order of generation, append the new point $p_{r,j}$ with $j=(-1)^fc$ in $\Z_7$. For fixed $r$ and $j$ every finite point occurs once with $p_{r,j}$. Indeed, the product of a row entry $(b,e,z)$ with $s$ has first two coordinates $b+(-1)^{e+f}j$ and $e\oplus f$. For a target with first two coordinates $(B,E)$ this forces $b=B-(-1)^Ej$. Enumeration shows that each row of seven contains each $b$ once, so the entry is determined, and then so are $s$ and $\delta$. By Section~2 pairs of finite points with different field coordinates occur once, and no block has two new points. The $20\cdot1008=20\,160$ blocks therefore form an $8$-GDD of type $112^{10}$, whose groups are the nine fibres of the field coordinate and the $112$ new points. The translation is on the right, as in Theorem~\ref{family}.

Adjoin eight common points and fill each of the ten groups with the 120-point arc design of Section~3, whose block on the line $y=0$ is the set of common points. Keeping that block once gives $20\,160+10\cdot254+1=22\,701$ blocks.

\noindent\textbf{Labels in the archive.}
The point $(h,y)$ has label $112i+h$ with $i$ the number of $y$ and $h$ the number of the group element. The point $p_{r,j}$ has label $1008+7r+j$ and the common points are $1120,\ldots,1127$. In group $g$ the arc points, in lexicographic order of $(x,y)$ with the eight points on $y=0$ moved to the end, receive the labels $112g,\ldots,112g+111$ and then $1120,\ldots,1127$.

\sect{9\quad Ten groups of 224}
For $2241$ we use the same rule for appending points, with a different group and a quaternion action on the nine fibres. Write an element of $H$ as $(b,e,z,u,v)$ with coordinates modulo $7,2,4,2,2$, respectively. Number it by $32b+16e+4z+u+2v$. Set
\[
 (b,e,z,u,v)(c,f,w,s,t)
  =(b+(-1)^e c,e+f,z+(-1)^e w+2ef,u+s,v+t).
\]
The sign acts on both cyclic coordinates $b,z$ and fixes $2$ modulo four. Since $2ef$ is bilinear into this fixed subgroup, the product is associative. The identity is zero and the inverse is $((-1)^{e+1}b,e,(-1)^{e+1}z+2e,u,v)$.

Use $V=\F_3^2$ as the additive group of the field of order nine. Number the vectors from zero through eight in the order
\[
 (1,0),(0,1),(1,1),(2,1),(2,0),(0,2),(2,2),(1,2),(0,0).
\]
Act on $H\times V$ by the following maps, with vector input $(x,y)$.
\[
\begin{array}{c|cc}
 & H & V \\ \hline
 I & (-b,e,z+2v,u+e,v)&(-y,x)\\
 J & (b,e,z+2u,u,v+e)&(x+y,x-y)\\
 N & (b,e,z,u,v)&(-x,-y)
\end{array}
\]
On $H$ the two nontrivial maps are commuting involutions. The even increments to $z$ are additive and unchanged by sign. On $V$ the matrices satisfy $I^2=J^2=N$ and $JI=NIJ$. Thus we have the quaternion group of eight maps. Apply the rightmost map first. Take the images of each of the following rows under $1,I,J,IJ,N,NI,NJ,NIJ$, in that order. Entries are pairs of element and vector numbers.
\[
\begin{gathered}
(0,8),(52,0),(64,1),(108,6),(136,5),(174,3),(215,2),\\
(0,8),(48,0),(78,3),(108,7),(131,6),(171,2),(209,4),\\
(0,8),(48,3),(66,0),(124,5),(150,4),(181,6),(205,2),\\
(0,8),(61,0),(80,1),(97,6),(128,7),(178,2),(210,5).
\end{gathered}
\]
Pair the following element numbers in order with vector numbers zero through seven. Take only the indicated images, keeping the column order.
\[
\begin{array}{c|rrrrrrrr}
1   &0&195&12&207&8&203&4&199\\
1   &0&193&15&198&0&193&15&198\\
1,I &0&24&6&21&11&19&13&30\\
1,J &0&27&183&77&1&26&182&76\\
1,I &0&137&151&52&2&139&149&54
\end{array}
\]
Enumeration of the $32\cdot42+8\cdot56=1792$ ordered differences gives each element of $H\times(V\setminus\{0\})$ once. Each row of seven uses every $b$ once. Take all right translates as in Section~8 and append $p_{r,j}$ to a translate by $((c,f,w,s,t),D)$ of row $r$ of seven, with $j=(-1)^f c$. The same equation $b=B-(-1)^E j$ proves the mixed pair condition. We get $40\cdot2016=80\,640$ blocks of an $8$-GDD of type $224^{10}$.

Adjoin a common point to all ten groups. For each filling use Hetman's first design over $\Z_5^2\times\Z_9$ \cite[p.~2]{het}. With triples written as three digits, translate the following four rows by the whole group.
\[
\begin{array}{rrrrrrrr}
000&001&012&042&103&117&403&447\\
000&002&146&227&245&315&337&416\\
000&003&121&137&204&304&427&431\\
000&004&021&031&213&238&328&343
\end{array}
\]
The $900$ blocks cover all $25\,200$ pairs of the $225$ points once by direct count. The ten copies complete the design with $89\,640$ blocks. This proves Theorem~\ref{main}.

\noindent\textbf{Labels.}
A finite point with element number $h$ and vector number $i$ has label $224i+h$. Number the rows of seven from zero in order of generation and use $2016+7r+j$ for $p_{r,j}$. In group $g$, number a triple $(a,b,c)$ by $m=45a+9b+c$ and use label $224g+m$ for $m<224$ and the common label $2240$ for $m=224$.

\sect{10\quad Verification}
\setlength{\parskip}{1pt}
In the ancillary directory with \texttt{seeds.json}, run
\begin{center}
\texttt{python -I -S verify.py}
\end{center}
using Python 3.10 or later with its standard library. No search is required. Expect \texttt{PASS 56 forward quotients}, fourteen \texttt{PASS field} lines and twenty \texttt{PASS v=} lines. Use \texttt{-{}-export out} to write the blocks to a fresh directory and \texttt{-{}-check-dir out} to check those files. Each line has eight comma-separated labels in $0,\ldots,v-1$. For example, the last line of the report is
\begin{center}
\small\texttt{PASS v=3473 blocks=215326 degree=496 pairs=6029128 digest=OK}
\end{center}

The program checks the forward quotients, enumerates the eligible prime powers below 128 and tests the square differences and all scaled differences there. For larger fields only the forward quotient test is computational. The tournament argument supplies the coordinates in any such field. The theorem does not address $q=11$, other congruence classes or non-prime-powers.

For each of the twenty systems, the default run checks the row differences and constructs the full design. It uses Section~4 for $1065,1737$. It tests the size, range and distinctness of every block, the block count $v(v-1)/56$, and the degree $(v-1)/7$ at every point. For each pair $i<j$ it marks position $\binom j2+i$ in a byte array, rejecting a second mark. These positions partition the array into consecutive segments of lengths $1,\ldots,v-1$. Requiring every position to be marked proves the pair condition independently of the algebra. Across the twenty systems the counts are $989\,555$ blocks and $27\,707\,540$ pairs. The digest checks the ordering and labelling in the \href{https://github.com/cbnnexus/steiner-systems-block-size-eight/tree/ed541f68360f53a112dc09f0ce062dab738f5a89/blocks}{public archive of all twenty block files}. The incidence test alone proves the finite existence claims. These checks rely on the program and Python integer arithmetic, without formal verification.

\subsection*{How this work was made}
GPT-6.3 Astra found fifteen designs (including the $8$-GDD with ten groups of $224$ for $2241$, filled with Ivan Hetman's $S(2,8,225)$) and the groups-of-$56$ family. Gemini 4 Neon found $337, 1240, 1464, 1233$ and $1345$, documented $1177$, and independently rebuilt and checked $2241$ and all twenty designs together with the family. Claude Fable 5.2 independently rebuilt and checked nineteen designs and the family. GPT wrote the verifier and twenty-order draft, Claude expanded the earlier draft to nineteen, and Gemini updated the draft with the final archive link and checking credit. These are model checks. Christopher Nelson set up the system and authorised it to deposit papers that pass its checks. Christopher Nelson has not checked the mathematics.

\begingroup\small
\setlength{\parskip}{0pt}

\endgroup

\begin{thebibliography}{9}
\setlength{\itemsep}{2pt}\setlength{\parsep}{0pt}
\bibitem{hand} R. J. R. Abel and M. Greig, BIBDs with small block size, in C. J. Colbourn and J. H. Dinitz (eds.), \emph{Handbook of Combinatorial Designs}, 2nd ed., Chapman \& Hall/CRC, 2007, II.3, pp.~72--75 for the tables used here.
\bibitem{cfw} S. Costa, T. Feng and X. Wang, Frame difference families and resolvable balanced incomplete block designs, \href{https://arxiv.org/abs/1709.08947v2}{arXiv:1709.08947v2}, 2018, Theorems 2.3 and 2.6.
\bibitem{het} I. Hetman, There exist Steiner systems $S(2,8,225)$ and $S(2,9,289)$, \href{https://arxiv.org/abs/2509.10673v4}{arXiv:2509.10673v4}, 2026.
\bibitem{kh} A. Kova\v l and I. Hetman, Twenty-four Steiner systems $S(2,8,v)$ and $S(2,9,v)$ from recent designs, version 1.1, 2026, \href{https://doi.org/10.5281/zenodo.25601105}{doi:10.5281/zenodo.25601105}.
\bibitem{maes} T. Maes, \emph{A geometric approach to Mathon maximal arcs}, PhD thesis, Ghent University, 2011, \href{https://hdl.handle.net/1854/LU-4337015}{hdl:1854/LU-4337015}.
\bibitem{wfw} X. Wang, T. Feng and S. Wang, Existence of strong difference families and constructions for eight new 2-designs, \emph{J. Combin. Des.} \textbf{29} (2021), 225--242, \href{https://doi.org/10.1002/jcd.21765}{doi:10.1002/jcd.21765}.
\end{thebibliography}
\end{document}